\documentclass{amsart}
\usepackage[margin=0.5in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,framed}
\usepackage{todonotes}
\usepackage{tikz}

\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rank}{rank}

\usepackage[numbers,sort&compress]{natbib}

\usepackage[colorlinks=true]{hyperref}
\usepackage[nameinlink]{cleveref}

\usepackage{xcolor}

\hypersetup{
    colorlinks=true,      
    linkcolor=blue,       
    citecolor=teal,       
    urlcolor=magenta      
}

\theoremstyle{definition}
\newtheorem{theorem}{\textbf{Theorem}}[section]
\newtheorem{lemma}[theorem]{\textbf{Lemma}}
\newtheorem{proposition}[theorem]{\textbf{Proposition}}
\newtheorem{corollary}[theorem]{\textbf{Corollary}}
\newtheorem{definition}[theorem]{\textbf{Definition}}

\newtheorem*{remark}{Remark}

\newtheorem*{examplex}{Example}

\newenvironment{example}
  {\pushQED{\qed}\examplex}
  {\popQED\endexamplex}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{definition}{Definition}{Definitions}

\numberwithin{equation}{section}

\DeclareEmphSequence{\bfseries}

\usepackage{booktabs}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\WaringRR}{\operatorname{Waring}_{\RR}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Hess}{Hess}

\usepackage{graphicx,needspace}
\usetikzlibrary{arrows.meta,calc}

\definecolor{ink}{HTML}{173348}
\definecolor{sea}{HTML}{16695F}

\ifdefined\DeclareUnicodeCharacter
    \DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\fi

\setlist[enumerate]{label=(\roman*),leftmargin=*}

\title[Real Waring rank of ternary quartics]{The maximum real Waring rank of a ternary quartic}
\author{}
\thanks{Contributor: Kevin Dao. }
\date{\today}

\begin{document}
\begin{abstract}
It is shown that every real ternary quartic has real Waring rank at most seven. 
\end{abstract}

\maketitle

\vspace{-1.0cm}

\tableofcontents

\vspace{-3em}
\begingroup\setlength{\parskip}{7pt}
\begin{small}

\begingroup
\renewcommand{\addtocontents}[2]{}
\section*{Provenance Statement}
\endgroup
The problem formulation and central conjecture were proposed by humans.
Computational experiments supplied families of examples, helped eliminate unsuccessful proof strategies and informed the subsequent development of the proof. 
ChatGPT was used to analyze computational evidence, investigate the literature, develop proof strategies, test intermediate claims and assist with the Lean 4 formalization. 
The mathematical results have been formally verified in Lean 4 using Mathlib. 
The present manuscript provides a human-readable exposition and occasionally uses alternative mathematical arguments compared to the Lean 4 proof.
The human contributor has reviewed the mathematical arguments and assumes responsibility for the correctness and exposition of the manuscript.
\end{small}
\endgroup

\begingroup
\renewcommand{\addtocontents}[2]{}
\section*{Road Map of the Proof}
\endgroup

\begin{center}
\begin{tikzpicture}[
  font=\small,
  card/.style={
    draw=ink!50,
    fill=ink!3,
    text=ink,
    rounded corners=2pt,
    align=center,
    inner sep=4pt,
    anchor=north
  },
  wide/.style={
    card,
    text width=\dimexpr\linewidth-10pt\relax
  },
  side/.style={
    card,
    text width=\dimexpr.5\linewidth-15pt\relax
  },
  result/.style={
    wide,
    draw=sea,
    fill=sea!7,
    text=sea!80!black
  },
  link/.style={
    -{Stealth[length=1.7mm]},
    draw=ink!70,
    line width=.65pt
  },
  next/.style={yshift=-4mm}
]

\node[wide] (assume) {
  \textbf{Suppose both alternatives in \Cref{alternative} fail.}};

\node[side,anchor=north west] (radial)
at ([next]assume.south west) {
  \textbf{No zero section or triple root}\\
  \Cref{ker-radial}};

\node[side,anchor=north east] (klein)
at ([next]assume.south east) {
  \textbf{A special line up to sign}\\
  \Cref{spin-zero,spin-line}};

\node[wide] (square)
at ([next]current bounding box.south) {
  \textbf{Only the square section remains.}\\
  \Cref{inc-trisecant} gives a regular trisecant, a contradiction.};

\node[result] (alt)
at ([next]square.south) {
  \textbf{\Cref{alternative}.\quad
  At least one of the following holds.}};

\node[side,anchor=north west] (mix)
at ([next]alt.south west) {
  \textbf{A vanishing mixed polar}\\
  \Cref{bin-mixed}\\
  $3+4=7$};

\node[side,anchor=north east] (tris)
at ([next]alt.south east) {
  \textbf{A regular trisecant}\\
  \Cref{mov-seven} and \Cref{bin-square}\\
  $3+4=7$ or $3+1+3=7$};

\node[result] (max)
at ([next]current bounding box.south) {
\textbf{\Cref{main}.\quad
The maximum real Waring rank is seven.}\\
The quartic in \Cref{sec:witness} attains the bound.\\
{\small \Cref{bin-shift} and \Cref{bin-moving}
give the binary estimates.}};

\draw[link] (assume.south -| radial) -- (radial.north);
\draw[link] (assume.south -| klein) -- (klein.north);
\draw[link] (radial.south) -- (square.north -| radial);
\draw[link] (klein.south) -- (square.north -| klein);
\draw[link] (alt.south -| mix) -- (mix.north);
\draw[link] (alt.south -| tris) -- (tris.north);
\draw[link] (mix.south) -- (max.north -| mix);
\draw[link] (tris.south) -- (max.north -| tris);
\draw[link] (square.south) -- (alt.north);
\end{tikzpicture}
\end{center}

\section{Introduction}\label{sec:rank}

The Waring problem for homogeneous polynomials asks how many powers of linear forms are needed to express a given polynomial.
The answer depends on the degree, the number of variables, the coefficients of the polynomial and the underlying field.
In this paper, we determine the maximum real Waring rank of a homogeneous polynomial of degree four in three variables i.e. a real ternary quartic.

Throughout the paper, let $V=\RR^3$.
We use bold letters for vectors in $V$ and write $x,y,z$ for scalar coordinates.
Thus, relative to a basis $\mathbf{p},\mathbf{q},\mathbf{n}$ of $V$, a vector $\mathbf{x}\in V$ has the expression $\mathbf{x}=x\mathbf{p}+y\mathbf{q}+z\mathbf{n}$.
We identify a quartic form $F\colon V\to\RR$ with its coordinate polynomial in $\RR[x,y,z]_4$, the space of homogeneous polynomials of degree four, including zero.

\begin{definition}\label[definition]{rank}
A \emph{real Waring decomposition of length $n$} of $F$ is a polynomial identity
\[
    F(x,y,z)=\sum_{i=1}^{n}c_i\mathcal{L}_i(x,y,z)^4,
    \qquad
    \mathcal{L}_i(x,y,z)=a_i x+b_i y+d_i z,
\]
where $n$ is a nonnegative integer and $a_i,b_i,c_i,d_i\in\RR$.
The coefficients $c_i$ are called \emph{weights} and may have either sign.

The \emph{real Waring rank} $\WaringRR(F)$ is the least such $n$, with the empty sum representing zero.
The same definition applies to binary forms and, more generally, to homogeneous polynomials of arbitrary degree.
\end{definition}

The fourth powers of real linear forms span $\RR[x,y,z]_4$.
Indeed, any linear functional vanishing on $(ax+by+cz)^4$ for all $a,b,c\in\RR$ vanishes on every quartic monomial by comparison of coefficients in $a,b,c$.
Thus $\WaringRR(F)$ is well-defined.
Concatenating decompositions also gives $\WaringRR(F+H)\leq\WaringRR(F)+\WaringRR(H)$.
Our main result is the following.

\begin{theorem}\label[theorem]{main}
Every real ternary quartic is a linear combination of at most seven fourth powers of real linear forms, and the bound is sharp.
Equivalently, $\max_{F\in\RR[x,y,z]_4}\WaringRR(F)=7$.
\end{theorem}

\subsection{Historical background}

Over $\CC$, one distinguishes the \emph{generic rank}, attained on a nonempty Zariski open subset of the coefficient space, from the \emph{maximum rank}, attained by at least one form.

Ternary quartics occupy a distinguished place in the classical Waring problem.
A parameter count suggests that five fourth powers should suffice to represent a general ternary quartic, since $\dim_{\CC}\CC[x,y,z]_4=\binom{6}{4}=15=5\cdot3$.
This prediction fails.

The classical obstruction can be expressed using the middle catalecticant.
For a ternary quartic $F$, consider the middle catalecticant map $C_F\colon\CC[\partial_x,\partial_y,\partial_z]_2
\to\CC[x,y,z]_2$ given by $D\mapsto D(F)$. 
Both spaces have dimension six.
Since every second derivative of $\mathcal{L}^4$ is a multiple of $\mathcal{L}^2$, a sum of five fourth powers satisfies $\rank C_F\leq5$.
The condition $\det C_F=0$ is the classical Clebsch invariant characterizing quartics admitting an apolar conic \cite[Theorem~27]{Ottaviani}.

The Alexander--Hirschowitz theorem \cite[Theorem~2.9]{OV} establishes that the generic complex Waring rank of a ternary quartic is six.
Indeed, ternary quartics constitute one of the exceptional cases in the classification of defective Veronese varieties.

The maximum complex rank was determined by Kleppe in his 1999 thesis.
De Paris subsequently obtained another proof using decompositions of ternary quartics into binary forms \cite[Propositions~3.1, 4.1, 5.1 and 5.2]{DP}.
The resulting equality is $\max_{F\in\CC[x,y,z]_4}\operatorname{Waring}_{\CC}(F)=7$.

Over $\RR$, several different ranks may occur on Euclidean open subsets of the coefficient space.
A rank is called \emph{typical} if the forms of that rank contain a nonempty Euclidean open subset.

Blekherman and Teitler \cite[Theorems~2 and~3]{BT} proved that the minimum typical real rank equals the generic complex rank and that the maximum real rank is at most twice the minimum typical rank.
For ternary quartics, these results give
\[
\min\{\text{typical real ranks}\}=6
\qquad\&\qquad
\max_{F\in\RR[x,y,z]_4}\WaringRR(F)\leq12.
\]

More precise results were obtained by Bernardi, Blekherman and Ottaviani \cite[Theorem~1.2(3) and Proposition~4.1]{BBO}.
They established that six and seven are typical real ranks of ternary quartics and that every typical real rank belongs to $\{6,7,8\}$.
In particular, their work established that the maximum real rank is at least seven.

Micha{\l}ek, Moon, Sturmfels and Ventura further investigated the geometry of the region of ternary quartics admitting real decompositions of length six.
They proved that its algebraic boundary is reducible and contains an irreducible component of degree $51$ \cite[Theorem~4.1]{MMSS}.

The distinction between typical and maximum rank is important here.
An upper bound on typical ranks does not exclude the existence of exceptional forms of higher rank.

Oneto and Ventura \cite[Question~7]{OV} explicitly asked whether there exists a real ternary quartic of real Waring rank eight.
\Cref{main} answers their question in the negative and shows that the maximum real and complex Waring ranks agree for ternary quartics.
Combining \Cref{main} with \cite[Theorem~1.2(3) and Proposition~4.1]{BBO} also determines all typical real ranks of ternary quartics.

\begin{corollary}\label[corollary]{typical}
The typical real Waring ranks of ternary quartics are precisely six and seven.
\end{corollary}

\begin{proof}
Both six and seven are typical by \cite[Theorem~1.2(3)]{BBO}.
No smaller rank is typical by \cite[Proposition~4.1]{BBO}, and no larger rank occurs by \Cref{main}.
\end{proof}

\subsection{Outline of the proof}

Our approach is based on the geometry of the cubic polars of a ternary quartic and the Hessian curves associated to these cubics.

The main geometric result, \Cref{alternative}, establishes that every real ternary quartic satisfies at least one of two conditions.
Either a mixed quadratic polar vanishes in two independent directions, or a cubic polar admits a regular trisecant.

The first condition allows us to express the quartic as a sum of two binary quartics.
By adjusting a coefficient shared by the two summands, we obtain a decomposition of length at most $3+4=7$ in \Cref{bin-mixed}.

The second condition allows us to construct a decomposition of a cubic polar into four weighted cubes, one of which is prescribed by the trisecant.
A perturbation of this prescribed cube, followed by integration, gives a decomposition of length at most seven in \Cref{mov-seven}.

The existence of one of these two configurations is established in \Cref{sec:kernels,sec:spin,sec:inc}.
The argument combines properties of quadratic polars with Klein's formula for real flexes and solitary bitangents of plane curves.

Finally, \Cref{sec:witness} recalls a ternary quartic of real Waring rank seven, establishing sharpness.

\subsection{Formal verification}

Theorems~\ref{main} and~\ref{alternative}, together with \Cref{typical}, have been formally verified in Lean~4 using Mathlib.
The formalization is available at
\begin{center}
    \url{https://github.com/daokevin06/RealTernaryQuarticLEAN}.
\end{center}

The formalization follows the same overall argument as the manuscript, including the rank-seven example of \Cref{sec:witness} and the application of Klein's formula in \Cref{sec:spin}.
Several intermediate arguments differ.
In \Cref{sec:move}, Lean uses an equivalent parametrization of the cubic decomposition when applying the implicit function theorem.
In \Cref{sec:kernels}, some determinant calculations are performed in different coordinates.
In \Cref{sec:inc}, Lean expresses the final rank argument in terms of complementary minors.

Where the manuscript invokes results from the literature, Lean establishes the special cases required for ternary quartics.
In particular, the formalization proves Klein's formula in degree four using a winding-number argument.

The principal formal statements are
\texttt{geometric\_alternative} and
\texttt{polynomial\_maximum\_rank\_seven},
located in \texttt{Main.lean} and \texttt{Polynomial.lean}, respectively.
The repository's README provides a statement-by-statement correspondence with the manuscript and instructions for independently verifying the formalization.

\subsection{Preliminaries}\leavevmode\par

\begin{definition}\label[definition]{polar}
A \emph{polarization} of $F$ is a symmetric four-linear form $\mathcal{T}\colon V^4\to\RR$ with diagonal $F$ i.e.
\[
F(\mathbf{x})=\mathcal{T}(\mathbf{x},\mathbf{x},\mathbf{x},\mathbf{x})
\qquad(\mathbf{x}\in V).
\]
We abbreviate $\mathcal{T}(\mathbf{u},\mathbf{v},\mathbf{w},\mathbf{r})$ by $\langle\mathbf{u}\mathbf{v}\mathbf{w}\mathbf{r}\rangle$ and use exponents for repeated arguments.
For $\mathbf{e},\mathbf{p},\mathbf{u}\in V$ we define the \emph{cubic polar}, the \emph{mixed quadratic polar} and the \emph{quadratic polar}, respectively, by
\[
\begin{aligned}
\mathcal{F}_{\mathbf{e}}(\mathbf{x})
=\langle\mathbf{e}\mathbf{x}^3\rangle
\qquad\&\qquad
\mathcal{B}(\mathbf{p},\mathbf{u})(\mathbf{v},\mathbf{w})=\langle\mathbf{p}\mathbf{u}\mathbf{v}\mathbf{w}\rangle
\qquad\&\qquad
\mathcal{Q}_{\mathbf{p}}=\mathcal{B}(\mathbf{p},\mathbf{p}).
\end{aligned}
\]
Both quadratic polars are symmetric bilinear forms on $V$.
For such a form $M$ we write $M\mathbf{v}=M(\mathbf{v},\cdot)\in V^*$.
Unless stated otherwise, we take determinants and traces in the standard basis.
\end{definition}

\begin{lemma}\label[lemma]{bridge}
Every quartic form on $V$ has a unique polarization.
\end{lemma}

\begin{proof}
For $\mathbf{u}_1,\ldots,\mathbf{u}_4\in V$ define $\mathcal{T}(\mathbf{u}_1,\ldots,\mathbf{u}_4)
=\frac{1}{4!}[t_1t_2t_3t_4]\,
F(t_1\mathbf{u}_1+\cdots+t_4\mathbf{u}_4)$,
where brackets extract the indicated coefficient. We leave verifying uniqueness to the reader.
\end{proof}

Multilinearity gives
\begin{equation}\label{polar-line}
\begin{aligned}
F(\mathbf{x}+t\mathbf{e})
=F(\mathbf{x})+4t\mathcal{F}_{\mathbf{e}}(\mathbf{x})
+6t^2\mathcal{Q}_{\mathbf{e}}(\mathbf{x},\mathbf{x})+4t^3\mathcal{F}_{\mathbf{x}}(\mathbf{e})+t^4 F(\mathbf{e}).
\end{aligned}
\end{equation}
Writing $D_{\mathbf{e}}$ for the directional derivative along $\mathbf{e}$, we obtain
\[
D_{\mathbf{e}}F=4\mathcal{F}_{\mathbf{e}}
\qquad\&\qquad
D_{\mathbf{p}}D_{\mathbf{u}}F(\mathbf{x})
=12\mathcal{B}(\mathbf{p},\mathbf{u})(\mathbf{x},\mathbf{x}).
\]

\begin{definition}\label[definition]{line-section}
The \emph{line section} of $F$ along the projective line $\PP(P)$ where $P\subseteq V$ is a $2$-dimensional linear subspace is the restriction $F|_P$ of $F$ to $P$.

In a basis $\mathbf{p},\mathbf{q}$ of $P$ the section is the binary quartic
\[
F(x\mathbf{p}+y\mathbf{q})
=\sum_{j=0}^4\binom{4}{j}
\langle\mathbf{p}^{4-j}\mathbf{q}^{j}\rangle x^{4-j}y^j.
\]
For a nonzero section the multiplicity at $[\mathbf{p}]$ is the largest integer $m$ for which $y^m$ divides this polynomial.
A change of basis preserves projective root multiplicities.
\end{definition}

\begin{definition}\label[definition]{trisecant}
For $\mathbf{e}\in V$ the \emph{Hessian determinant cubic} of the cubic polar $\mathcal{F}_{\mathbf{e}}$, with our normalization, is\footnote{Exercise for the reader, verify the second equality!}
\[
\mathcal{G}_{\mathbf{e}}(\mathbf{x})
=\det\mathcal{B}(\mathbf{e},\mathbf{x})
=6^{-3}\det\Hess\mathcal{F}_{\mathbf{e}}(\mathbf{x}).
\]
Indeed, differentiating the cubic twice gives $\Hess\mathcal{F}_{\mathbf{e}}(\mathbf{x})=6\mathcal{B}(\mathbf{e},\mathbf{x})$.

\noindent A direction $\mathbf{e}$ is \emph{regular} if $\mathcal{G}_{\mathbf{e}}(\mathbf{e})=\det\mathcal{Q}_{\mathbf{e}}\ne0$.

\noindent A \emph{regular trisecant} is a pair $(\mathbf{e},\mathbf{k})\in V\times V$ with $\mathbf{e}$ regular for which the binary cubic
\[
(s,t)\longmapsto\mathcal{G}_{\mathbf{e}}(s\mathbf{e}+t\mathbf{k})
\]
has three distinct real projective roots.
In particular $\mathbf{e}$ and $\mathbf{k}$ are independent, since $\mathbf{k}=a\mathbf{e}$ would give $(s+at)^3\mathcal{G}_{\mathbf{e}}(\mathbf{e})$.
\end{definition}

\begin{example}
For $F(x,y,z)=x^4+y^4+z^4$ and $\mathbf{e}=(1,1,1)$ we have
\[
    \mathcal{F}_{\mathbf{e}}(\mathbf{x})=x^3+y^3+z^3
    \qquad\&
    \qquad \mathcal{B}(\mathbf{e},\mathbf{x})=\diag(x,y,z)
    \qquad\&
    \qquad \mathcal{G}_{\mathbf{e}}(\mathbf{x})=xyz.
\]
Thus $\mathcal{G}_{\mathbf{e}}(\mathbf{e})=1$ and $\mathbf{e}$ is regular.
With $\mathbf{k}=(-1,0,1)$ we get $\mathcal{G}_{\mathbf{e}}(s\mathbf{e}+t\mathbf{k})=s(s-t)(s+t)$.
The three roots $[0:1]$, $[1:1]$ and $[-1:1]$ show that $(\mathbf{e},\mathbf{k})$ is a regular trisecant.
\end{example}

\begin{remark}
Consider a regular trisecant $(\mathbf{e},\mathbf{k})$. If $A=\mathcal{Q}_{\mathbf{e}}^{-1}\mathcal{B}(\mathbf{e},\mathbf{k})$, then we have that
\[
\mathcal{G}_{\mathbf{e}}(s\mathbf{e}+t\mathbf{k})
=\det(\mathcal{Q}_{\mathbf{e}})\det(sI+tA)
\]
gives three distinct real eigenvalues of $A$.
\end{remark}

\begin{theorem}\label[theorem]{alternative}
Let $\mathcal{T}\colon V^4\to\RR$ be symmetric and four-linear with diagonal $F$.
At least one of the following holds.
\begin{enumerate}
    \item There are independent vectors $\mathbf{p},\mathbf{u}\in V$ with $\mathcal{B}(\mathbf{p},\mathbf{u})=0$.
    \item The quartic $F$ admits a regular trisecant.
\end{enumerate}
\end{theorem}

The two cases give the upper bound by \Cref{bin-mixed} and \Cref{mov-seven}, respectively.
The proof of \Cref{alternative} uses \Cref{sec:kernels,sec:spin,sec:inc} and concludes in \Cref{Section:ProofOfTheMainResults}.

\subsection{Notations at a Glance}

The scalar coordinates of $\mathbf{x}\in V=\RR^3$ are $x,y,z$.
In a basis $\mathbf{p},\mathbf{q},\mathbf{n}$ of $V$ this means one can write $\mathbf{x}=x\mathbf{p}+y\mathbf{q}+z\mathbf{n}$.
The forms below are defined in \Cref{rank,polar,trisecant}.
\par\medskip
\noindent
\renewcommand{\arraystretch}{1.45}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
\textbf{Symbol} & \textbf{Meaning}\\
\midrule
$\mathbf{e},\mathbf{k},\mathbf{p},\mathbf{u},\mathbf{x}$ & Vectors in $V$\\
$P,\ \PP(P)$ & A plane in $V$ and the corresponding projective line\\
$\ell,\ \mathcal{L}_i$ & Real linear forms in $V^*$\\
$f,\ F$ & A quadratic form and a quartic form, respectively\\
$\mathcal{T}$ & Symmetric four-linear polarization of $F$\\
$\mathcal{F}_{\mathbf{e}}(\mathbf{x})$ & Cubic polar $\mathcal{T}(\mathbf{e},\mathbf{x},\mathbf{x},\mathbf{x})$\\
$\mathcal{B}(\mathbf{p},\mathbf{u})$ & Mixed polar $\mathcal{T}(\mathbf{p},\mathbf{u},\cdot,\cdot)$\\
$\mathcal{Q}_{\mathbf{p}}$ & Quadratic polar $\mathcal{B}(\mathbf{p},\mathbf{p})$\\
$\mathcal{G}_{\mathbf{e}}(\mathbf{x})$ & Normalized Hessian determinant $\det\mathcal{B}(\mathbf{e},\mathbf{x})$\\
$\WaringRR(F)$ & Least number of real weighted fourth powers for $F$\\
\bottomrule
\end{tabular*}

\section{Binary quartics and squares of quadratics}\label{sec:binary}

We first ask when changing only the coefficient of $y^4$ reduces the real Waring rank of a binary quartic to at most three.
We use two consequences of Reznick's theorems.

\begin{theorem}[{Reznick \cite[Theorems~4.10 and~5.3]{Reznick}}]\label[theorem]{bin-shift}
Every real binary quartic has real Waring rank at most four.
Every real binary quartic of rank four splits into real linear factors.
\end{theorem}

\begin{remark}
Applying \Cref{bin-shift} to $x^3y$ and substituting any two linear forms $\ell,\mathcal{L}\in V^*$ gives
\begin{equation}\label{bin-diff}
    \WaringRR(\ell^3\mathcal{L})\leq4.
\end{equation}
\end{remark}

\begin{lemma}\label[lemma]{bin-moving}
Let $H_t\in\RR[x,y]_4$ and $\beta(t)\in\RR$ be defined for $t$ in a neighborhood of zero.
Suppose the coefficients of $H_t$ and the function $\beta$ are continuous at zero, with $y^3\nmid H_0$ and $\beta(0)\ne0$.
There are $\delta>0$ and $\sigma\in\{-1,1\}$ such that
\[
    \WaringRR\left(H_t(x,y)-\frac{\beta(t)}{t}y^4\right)\leq3
    \qquad(0<\sigma t<\delta).
\]
\end{lemma}

\begin{proof}
Suppose that a nonzero binary form splits over $\RR$. Setting $y=1$ gives a polynomial with only real roots.
For any such polynomial $g$, listing the roots $r_j$ with multiplicity gives
\[
(g')^2-gg''=-g^2\left(\frac{g'}{g}\right)'
=g^2\sum_j\frac1{(x-r_j)^2}\geq0
\qquad\bigl(g(x)\ne0\bigr).
\]
Since $y^3\nmid H_0$, the polynomial $H_0(x,1)$ has degree at least two.
Choose $r\in\RR$ with $\partial_x^2H_0(r,1)\ne0$.
For $g_t(x)=H_t(x,1)-\beta(t)/t$ only the constant term changes, so\footnote{To verify the displayed equality, expand the definition of $g_t$. This is easy and left to the reader.}
\[
\lim_{t\to0}t\bigl((g_t')^2-g_tg_t''\bigr)(r)
=\beta(0)\partial_x^2H_0(r,1)\ne0.
\]
For small $t$ of sign opposite to this limit, we get $((g_t')^2-g_tg_t'')(r)<0$.
Thus the shifted quartic cannot split over $\RR$, and \Cref{bin-shift} gives the bound.
\end{proof}

\begin{proposition}\label[proposition]{bin-mixed}
Let $\mathbf{p},\mathbf{u}\in V$ be independent.
If $\mathcal{B}(\mathbf{p},\mathbf{u})=0$, then $\WaringRR(F)\leq7$.
\end{proposition}

\begin{proof}
Complete $\mathbf{p},\mathbf{u}$ to a basis $\mathbf{p},\mathbf{u},\mathbf{n}$ of $V$ and write $\mathbf{x}=x\mathbf{p}+y\mathbf{u}+z\mathbf{n}$.
In the expansion of $\mathcal{T}(\mathbf{x},\mathbf{x},\mathbf{x},\mathbf{x})$, every term containing both $x$ and $y$ has $\mathbf{p}$ and $\mathbf{u}$ among the four arguments.
All terms involving $xy$ vanish\footnote{Since $D_{\mathbf{p}}D_{\mathbf{u}}F(\mathbf{x})=12 \mathcal{B}(\mathbf{p},\mathbf{u})(\mathbf{x},\mathbf{x})=0$.}, so for binary quartics $H$ and $K$ we have
\[
    F(\mathbf{x})=H(x,z)+K(y,z).
\]
If $z^3$ divides both summands, their sum is $z^3$ times a linear form, and \eqref{bin-diff} applies.

Otherwise interchange the summands if necessary so that $z^3\nmid H$.
We can transfer any multiple of $z^4$ between the two summands.
Apply \Cref{bin-moving} with $H_t=H$ and $\beta(t)=1$ to choose $t\ne0$ for which the first summand below has rank at most three.
By \Cref{bin-shift} the second has rank at most four.
Thus $\WaringRR(F)\leq\WaringRR\left(H-\frac{z^4}{t}\right)+\WaringRR\left(K+\frac{z^4}{t}\right)\leq 3+4=7$.
\end{proof}

\Needspace{10\baselineskip}
\begin{remark}
Over an algebraically closed field of characteristic zero, De Paris \cite[Proposition~2.5]{DP} proved that a ternary quartic annihilated by $D_{\mathbf{p}}D_{\mathbf{u}}$ for independent $\mathbf{p},\mathbf{u}$ has Waring rank at most seven.
Since $D_{\mathbf{p}}D_{\mathbf{u}}F(\mathbf{x})=12\mathcal{B}(\mathbf{p},\mathbf{u})(\mathbf{x},\mathbf{x})$, the vanishing of this derivative is equivalent to $\mathcal{B}(\mathbf{p},\mathbf{u})=0$.
Thus \Cref{bin-mixed} proves the real analogue.
\end{remark}

To handle the case where $F$ has a square, we use the real diagonal form of a symmetric matrix.

\begin{theorem}[{Sylvester's law of inertia \cite[Theorems~7.4.1 and~7.7.6]{Pinkham}}]
Every real symmetric matrix is congruent over $\RR$ to a diagonal matrix with entries in $\{-1,0,1\}$.
The numbers of positive, negative and zero entries are independent of the diagonalization.
\end{theorem}

\begin{lemma}\label[lemma]{bin-square}
For any real quadratic form $f$ on $V$ and any $d\in\RR$, we have $\WaringRR(df^2)\leq7$.
\end{lemma}

\begin{proof}
By Sylvester's law of inertia we can diagonalize $f$ and, after changing its sign if necessary, arrange that at most one diagonal entry is negative. One can choose linear forms $\ell_1,\ell_2,\ell_3$ so that $f=\ell_1^2+\ell_2^2+\ell_3^2\varepsilon$ where $\varepsilon\in\{+1,-1\}$. So we can just assume $f=x^2+y^2+\varepsilon z^2$.

Set $U=x^2+y^2$ and let
\[
    \mathcal{L}_1=2x\qquad\&\qquad
    \mathcal{L}_2=-x+\sqrt3\,y\qquad\&\qquad
    \mathcal{L}_3=-x-\sqrt3\,y.
\]
Then, one can check
\[
    \sum_{i=1}^3\mathcal{L}_i=0\qquad\&\qquad
    \sum_{i=1}^3\mathcal{L}_i^2=6U\qquad\&\qquad
    \sum_{i=1}^3\mathcal{L}_i^4=18U^2.
\]
For $h\in\RR$ the binomial theorem gives
\[
H_h=\frac1{18}\sum_{i=1}^3(\mathcal{L}_i+hz)^4
= U^2+hCz+2h^2Uz^2+\frac{h^4}{6}z^4
\qquad\&\qquad C=\frac29\sum_{i=1}^3\mathcal{L}_i^3.
\]
For distinct $s,t\in\RR$, direct expansion gives the following identity for some $c\in\RR$,
\begin{equation}\label{bin-triangle}
(U-stz^2)^2=\frac{sH_t-tH_s}{s-t}+cz^4.
\end{equation}
Set $s=2,t=-\varepsilon/2$.
Each of $H_s,H_t$ contributes at most three fourth powers, and $cz^4$ contributes at most one more.
Multiplication by $d$ changes only the weights and so the Waring rank of \Cref{bin-triangle} is bounded above by $\WaringRR(H_t)+\WaringRR(H_s)+\WaringRR(cz^4)\leq 3+3+1=7$.
\end{proof}

\section{A quartic of rank seven}\label{sec:witness}

Bernardi, Blekherman and Ottaviani \cite[Proposition~4.14]{BBO} established that the ternary quartic
\[
F(x,y,z)=z^4+2(x^2y^2+x^2z^2+y^2z^2)
-\frac{1}{10}(x^4+y^4)
\]
satisfies $\WaringRR(F)=7$. In particular, the upper bound $\WaringRR(F)\leq 7$ is sharp once established.

\section{From a regular trisecant to seven fourth powers}\label{sec:move}

We use a regular trisecant to prescribe a cube in a decomposition of the cubic polar.
Perturbing this cube and integrating the resulting decomposition will give the desired bound of seven.

\begin{lemma}\label[lemma]{mov-square}
Let $F$ be a quartic form on $V=\RR^3$ with polarization $\mathcal{T}$.
Suppose that $\det\mathcal{Q}_{\mathbf{p}}\ne0$ for some $\mathbf{p}\in V$ and that $F\ne d f^2$ for every $d\in\RR$ and every real quadratic form $f$ on $V$.
Then the pairs $(\mathbf{e},\mathbf{k})\in V\times V$ for which
\[
    \Delta(\mathbf{e},\mathbf{k})
    =\det\bigl(\mathcal{Q}_{\mathbf{e}}\mathbf{e},
               \mathcal{Q}_{\mathbf{e}}\mathbf{k},
               \mathcal{Q}_{\mathbf{k}}\mathbf{e}\bigr)\ne0
\]
form a Zariski open dense subset of $V\times V$.
\end{lemma}

\begin{proof}
It suffices to show that $\Delta$ is not identically zero.
Suppose, to the contrary, that $\Delta\equiv0$.

Choose any $\mathbf{a}\in V$ with $F(\mathbf{a})\det\mathcal{Q}_{\mathbf{a}}\ne0$.
Such a choice exists since both factors are nonzero polynomials.
Since $\mathcal{Q}_{\mathbf{a}}$ is nondegenerate and $\mathcal{Q}_{\mathbf{a}}(\mathbf{a},\mathbf{a})=F(\mathbf{a})\ne0$, the $\mathcal{Q}_{\mathbf{a}}$-orthogonal complement of $\mathbf{a}$ is a nondegenerate plane.
Choosing an orthogonal basis $\mathbf{u},\mathbf{v}$ of this plane gives
\[
    [\mathcal{Q}_{\mathbf{a}}]_{(\mathbf{a},\mathbf{u},\mathbf{v})}
    =\operatorname{diag}(h,\lambda,\mu),
    \qquad h\lambda\mu\ne0,
\]
where $h=F(\mathbf{a})$, $\lambda=\mathcal{Q}_{\mathbf{a}}(\mathbf{u},\mathbf{u})$, and $\mu=\mathcal{Q}_{\mathbf{a}}(\mathbf{v},\mathbf{v})$.
\noindent For $\mathbf{w}=y\mathbf{u}+z\mathbf{v}$, put
\[
q(y,z)=\langle\mathbf{a}^2\mathbf{w}^2\rangle
=\lambda y^2+\mu z^2,
\qquad
g(y,z)=\langle\mathbf{a}\mathbf{w}^3\rangle.
\]

\noindent Recall that $\Delta(\mathbf{a},\mathbf{w})
=\det\bigl(\mathcal{Q}_{\mathbf{a}}\mathbf{a},\mathcal{Q}_{\mathbf{a}}\mathbf{w},\mathcal{Q}_{\mathbf{w}}\mathbf{a}\bigr)=0$.
Thus the three linear forms appearing in this determinant are linearly dependent.
Writing their coordinate columns with respect to the basis dual to $\mathbf{a},\mathbf{u},\mathbf{v}$ gives the singular matrix
\[
    \begin{pmatrix}
        \langle\mathbf{a}^4\rangle&
        \langle\mathbf{a}^3\mathbf{w}\rangle&
        \langle\mathbf{a}^2\mathbf{w}^2\rangle\\
        \langle\mathbf{a}^3\mathbf{u}\rangle&
        \langle\mathbf{a}^2\mathbf{w}\mathbf{u}\rangle&
        \langle\mathbf{a}\mathbf{w}^2\mathbf{u}\rangle\\
        \langle\mathbf{a}^3\mathbf{v}\rangle&
        \langle\mathbf{a}^2\mathbf{w}\mathbf{v}\rangle&
        \langle\mathbf{a}\mathbf{w}^2\mathbf{v}\rangle
    \end{pmatrix}.
\]
Using $\mathcal{Q}_{\mathbf{a}}$-orthogonality and the identities
\[
g_y=3\langle\mathbf{a}\mathbf{w}^2\mathbf{u}\rangle \qquad\&\qquad g_z=3\langle\mathbf{a}\mathbf{w}^2\mathbf{v}\rangle,
\]
we obtain
\begin{equation}\label{eq:identitysupp}
    0=\det\begin{pmatrix}
        h&0&q\\
        0&\lambda y&g_y/3\\
        0&\mu z&g_z/3
    \end{pmatrix}
    =\frac h3(\lambda yg_z-\mu zg_y).
\end{equation}

Setting $y=0$ and $z=0$ in turn eliminates the two mixed monomials of $g$.
Writing $g=Ay^3+Bz^3$ and substituting into \eqref{eq:identitysupp} gives $\lambda Bz=\mu Ay$.
Comparing coefficients and using $\lambda\mu\ne0$ yields $A=B=0$, hence $g=0$.

Since $\mathbf{a}$ was arbitrary, we have proved that whenever $F(\mathbf{a})\det\mathcal{Q}_{\mathbf{a}}\ne0$,
\begin{equation}\label{eq:polar-implication}
    \langle\mathbf{a}^3\mathbf{w}\rangle=0
    \quad\Longrightarrow\quad
    \langle\mathbf{a}\mathbf{w}^3\rangle=0
    \qquad(\mathbf{w}\in V).
\end{equation}

We now determine $F(\mathbf{w})$ by applying \eqref{eq:polar-implication} to a nearby pair of vectors.
Fix $\mathbf{w}=y\mathbf{u}+z\mathbf{v}$ and, for $t\in\RR$, put
\[
\mathbf{a}_t=\mathbf{a}+t\mathbf{w}\qquad\&\qquad
\mathbf{w}_t=\langle\mathbf{a}_t^3\mathbf{a}\rangle\mathbf{w}-\langle\mathbf{a}_t^3\mathbf{w}\rangle\mathbf{a}.
\]
By construction, $\langle\mathbf{a}_t^3\mathbf{w}_t\rangle=0$.
Since $F(\mathbf{a}_t)\det\mathcal{Q}_{\mathbf{a}_t}\ne0$ for all sufficiently small $t$, \eqref{eq:polar-implication} gives $\langle\mathbf{a}_t\mathbf{w}_t^3\rangle=0$.
Expanding the coefficients of $\mathbf{w}_t$ modulo $t^2$ gives
\[
\langle\mathbf{a}_t^3\mathbf{a}\rangle\equiv h
\qquad 
\&
\qquad
\langle\mathbf{a}_t^3\mathbf{w}\rangle\equiv3tq
\pmod{t^2}.
\]
Consequently, $\mathbf{w}_t\equiv h\mathbf{w}-3tq\mathbf{a}\pmod{t^2}$, and multilinearity gives
\begin{align*}
0
=\langle\mathbf{a}_t\mathbf{w}_t^3\rangle
\equiv\langle(\mathbf{a}+t\mathbf{w})
(h\mathbf{w}-3tq\mathbf{a})^3\rangle
\equiv h^3\langle\mathbf{a}\mathbf{w}^3\rangle
+th^3\langle\mathbf{w}^4\rangle
-9th^2q\langle\mathbf{a}^2\mathbf{w}^2\rangle
\equiv t\bigl(h^3F(\mathbf{w})-9h^2q^2\bigr)
\bmod{t^2}.
\end{align*}
Comparing coefficients of $t$ yields
\[
    F(\mathbf{w})=\frac{9q^2}{h}.
\]

Finally, since $\langle\mathbf{a}^3\mathbf{w}\rangle
=\langle\mathbf{a}\mathbf{w}^3\rangle=0$, expanding by multilinearity gives
\begin{align*}
    F(x\mathbf{a}+y\mathbf{u}+z\mathbf{v})
    =hx^4+6x^2q+\frac{9q^2}{h}=\frac1h\bigl(hx^2+3\lambda y^2+3\mu z^2\bigr)^2.
\end{align*}
Thus $F$ is a scalar multiple of the square of a real quadratic form, contradicting our hypothesis.

Hence $\Delta$ is a nonzero polynomial, and its nonvanishing locus is Zariski open and dense in $V\times V$.
\end{proof}

\begin{lemma}\label[lemma]{mov-normal}
Let $(\mathbf{e},\mathbf{k})$ be a regular trisecant of $F$ with $\Delta(\mathbf{e},\mathbf{k})\ne0$.
There are linear coordinates $x,y,z\in V^*$ on $V$ in which $\mathbf{e}=(1,0,0)$, $\spn(\mathbf{e},\mathbf{k})=\ker z$ and
\begin{equation}\label{mov-normal-form}
    F=a(x+z)^4+{\color{red}4bxz^3}+c(x+\lambda y)^4+d(x+\mu y)^4+{\color{red}H(y,z)},
\end{equation}
where $H\in\RR[y,z]_4$ and $a,b,c,d,\lambda,\mu\in\RR$ satisfy $acd\lambda\mu(\lambda-\mu)\ne0$. The terms in red are highlighted for ease of reading.
\end{lemma}

\begin{proof}
Put $A=\mathcal{Q}_{\mathbf{e}}^{-1}\mathcal{B}(\mathbf{e},\mathbf{k})\colon V\to V$.
By \Cref{trisecant}, the cubic
\[
    \mathcal{G}_{\mathbf{e}}(\mathbf{k}-\theta\mathbf{e})
    =\det(\mathcal{Q}_{\mathbf{e}})\det(A-\theta I)
\]
has three distinct real roots, which we label $\theta_2<\theta_1<\theta_3$.
Symmetry\footnote{By definition of $A$ and symmetry of $\mathcal{T}$, $\mathcal{Q}_{\mathbf{e}}A\mathbf{e}
=\mathcal{B}(\mathbf{e},\mathbf{k})\mathbf{e}
=\mathcal{T}(\mathbf{e},\mathbf{k},\mathbf{e},\cdot)
=\mathcal{Q}_{\mathbf{e}}\mathbf{k}$.
Since $\mathcal{Q}_{\mathbf{e}}$ is invertible, $A\mathbf{e}=\mathbf{k}$.
Substituting this identity and applying symmetry once more gives
$\mathcal{Q}_{\mathbf{e}}A^2\mathbf{e}
=\mathcal{Q}_{\mathbf{e}}A\mathbf{k}
=\mathcal{B}(\mathbf{e},\mathbf{k})\mathbf{k}
=\mathcal{T}(\mathbf{e},\mathbf{k},\mathbf{k},\cdot)
=\mathcal{T}(\mathbf{k},\mathbf{k},\mathbf{e},\cdot)
=\mathcal{Q}_{\mathbf{k}}\mathbf{e}$.} gives $A\mathbf{e}=\mathbf{k}$ and
\[
    \mathcal{Q}_{\mathbf{e}}A^2\mathbf{e}
    =\mathcal{B}(\mathbf{e},\mathbf{k})\mathbf{k}
    =\mathcal{Q}_{\mathbf{k}}\mathbf{e}.
\]
Thus $\Delta(\mathbf{e},\mathbf{k})\ne0$ says that $\mathbf{e},A\mathbf{e},A^2\mathbf{e}$ form a basis.
Write $\mathbf{e}=\mathbf{v}_1+\mathbf{v}_2+\mathbf{v}_3$ with $A\mathbf{v}_i=\theta_i\mathbf{v}_i$.
No component vanishes, since $\mathbf{e},A\mathbf{e},A^2\mathbf{e}$ all lie in $\spn(\mathbf{v}_1,\mathbf{v}_2,\mathbf{v}_3)$.

Let $\mathcal{L}_1,\mathcal{L}_2,\mathcal{L}_3$ be the basis of $V^*$ dual to $\mathbf{v}_1,\mathbf{v}_2,\mathbf{v}_3$.
Since $\mathbf{e}=\sum_{i=1}^3\mathbf{v}_i$ and $\mathbf{k}=A\mathbf{e}=\sum_{i=1}^3\theta_i\mathbf{v}_i$, we have $\mathcal{L}_i(\mathbf{e})=1$ and $\mathcal{L}_i(\mathbf{k})=\theta_i$ for each $i=1,2,3$.
Set
\[
y=\frac{\mathcal{L}_3-\mathcal{L}_2}{\theta_3-\theta_2}
\qquad\&\qquad x=\mathcal{L}_2-(\theta_2-\theta_1)y
\qquad\&\qquad z=\mathcal{L}_1-x.
\]
These are coordinates since $\spn(x,y)=\spn(\mathcal{L}_2,\mathcal{L}_3)$ and $z$ lies outside this plane.
In these coordinates $\mathbf{e}=(1,0,0)$ and $\mathbf{k}=(\theta_1,1,0)$.

Since $\mathcal{Q}_{\mathbf{e}}A$ is symmetric, eigenvectors for distinct eigenvalues are $\mathcal{Q}_{\mathbf{e}}$-orthogonal.
The diagonal entries $a_i=\mathcal{Q}_{\mathbf{e}}(\mathbf{v}_i,\mathbf{v}_i)$ are nonzero by invertibility, and
\[
    \begin{aligned}
    \tfrac13 D_{\mathbf{e}}\mathcal{F}_{\mathbf{e}}(\mathbf{x})&=\mathcal{Q}_{\mathbf{e}}(\mathbf{x},\mathbf{x})=\sum_i a_i\mathcal{L}_i(\mathbf{x})^2
    \qquad\&\qquad
    \tfrac13 D_{\mathbf{k}}\mathcal{F}_{\mathbf{e}}(\mathbf{x})&=\mathcal{B}(\mathbf{e},\mathbf{k})(\mathbf{x},\mathbf{x})=\sum_i\theta_i a_i\mathcal{L}_i(\mathbf{x})^2.
    \end{aligned}
\]
Hence $\mathcal{F}_{\mathbf{e}}-\sum_i a_i\mathcal{L}_i^3$ has zero derivative along both $\mathbf{e}$ and $\mathbf{k}$, so depends only on $z$.
For some $b\in\RR$ we obtain
\begin{equation}\label{mov-cubes}
    \tfrac14\partial_x F=\mathcal{F}_{\mathbf{e}}
    =\sum_{i=1}^3a_i\mathcal{L}_i^3+{\color{red}bz^3}.
\end{equation}
Integrating in $x$ gives \eqref{mov-normal-form} with $(a,c,d)=(a_1,a_2,a_3)$, $\lambda=\theta_2-\theta_1$ and $\mu=\theta_3-\theta_1$.
\end{proof}

\begin{remark}
De Paris \cite[Proposition~3.1]{DP} proved that over an algebraically closed field of characteristic zero, a ternary quartic annihilated by three successive directional derivatives in independent directions has rank at most seven.
In \eqref{mov-normal-form} we have $\partial_x\partial_y\partial_z F=0$.
\end{remark}

\begin{proposition}\label[proposition]{mov-seven}
Let $F$ be a quartic form on $V=\RR^3$ with polarization $\mathcal{T}$.
If $F$ admits a regular trisecant, then $\WaringRR(F)\leq7$.
\end{proposition}

\begin{proof}
By \Cref{bin-square}, we may assume that $F$ is not a scalar multiple of the square of a quadratic form.
The regular trisecants form a nonempty Euclidean open set, since invertibility and the existence of three distinct real roots persist under small perturbations.
By \Cref{mov-square}, the polynomial $\Delta$ is nonzero and hence cannot vanish on this open set.
Choose a regular trisecant with $\Delta\ne0$ and use the coordinates of \Cref{mov-normal} to write
\[
    F=\sum_{i=1}^3 a_i\mathcal{L}_i^4+{\color{red}4bxz^3+H(y,z)},
    \qquad
    (\mathcal{L}_1,\mathcal{L}_2,\mathcal{L}_3)=(x+z,x+\lambda y,x+\mu y),
\]
where $(a_1,a_2,a_3)=(a,c,d)$ and $acd\lambda\mu(\lambda-\mu)\ne0$.
If $b=0$, the remainder is binary in $y,z$.
If $z^3\mid H$, write $H=z^3L(y,z)$, so the remainder is $z^3(4bx+L)$, again binary.
In either case, \Cref{bin-shift} gives $\WaringRR(F)\leq3+4=7$.

Suppose now that $b\ne0$ and $z^3\nmid H$.
Differentiating with respect to $x$, $\tfrac14\partial_x F=\sum_{i=1}^3 a_i\mathcal{L}_i^3+bz^3$.
The identity
\[
    4\int_0^x(z+st)^3\,dt=
    \begin{cases}
        4xz^3,&s=0,\\[2pt]
        \dfrac{(z+sx)^4-z^4}{s},&s\ne0
    \end{cases}
\]
suggests replacing $z^3$ by $(z+sx)^3$ in the cubic polar.
For $s\ne0$, integration would then give one fourth power and a multiple of $z^4$ that we can absorb into the binary remainder.

We claim that we can make this replacement while keeping the cubic polar fixed.
More precisely, for all sufficiently small $s$ we can write
\[
    \tfrac14\partial_x F=\sum_{i=1}^3 a_i(s)\mathcal{L}_i(s)^3+\beta(s)(z+sx)^3,
    \qquad \mathcal{L}_i(s)=x+u_i(s)y+v_i(s)z,
\]
with coefficients depending continuously on $s$ and satisfying
\[
    a_i(0)=a_i\qquad\&\qquad \mathcal{L}_i(0)=\mathcal{L}_i\qquad\&\qquad \beta(0)=b.
\]

To prove the claim, consider the polynomial map
\[
\begin{aligned}
\Phi_s\colon\RR^{10}&\longrightarrow\RR[x,y,z]_3,\qquad
\theta=((a_i,u_i,v_i)_{i=1}^3,\beta)
&\longmapsto\sum_{i=1}^3a_i(x+u_i y+v_i z)^3+\beta(z+sx)^3.
\end{aligned}
\]
Setting $\theta_0=(a,0,1,c,\lambda,0,d,\mu,0,b)$, we have $\Phi_0(\theta_0)=\tfrac14\partial_x F$.
Since $\dim\RR[x,y,z]_3=10$, equating coefficients in $\Phi_s(\theta)=\tfrac14\partial_x F$ gives ten equations in ten unknowns.
We show that the Jacobian of $\Phi_0$ at $\theta_0$ is invertible.

For a ternary cubic $G$, let $[G]\in\RR^{10}$ denote its coefficient column vector in a fixed monomial basis.
Differentiating with respect to the parameters $a_i,u_i,v_i$ and $\beta$ gives the $10\times10$ Jacobian matrix
\[
    \operatorname{Jac}\Phi_0(\theta_0)
    =\begin{pmatrix}
        M_1 & M_2 & M_3 & [z^3]
    \end{pmatrix},
    \qquad
    M_i=\begin{pmatrix}
        [\mathcal{L}_i^3] &
        [3a_i y\mathcal{L}_i^2] &
        [3a_i z\mathcal{L}_i^2]
    \end{pmatrix}.
\]
Since $a_i\ne0$ and $\mathcal{L}_i,y,z$ form a basis of $V^*$, the columns of $M_i$ span the space of cubic forms divisible by $\mathcal{L}_i^2$, namely
\[
    \mathcal{L}_i^2V^*
    =\spn(\mathcal{L}_i^2\mathcal{L}_1,\mathcal{L}_i^2\mathcal{L}_2,\mathcal{L}_i^2\mathcal{L}_3).
\]
As $\mathcal{L}_1,\mathcal{L}_2,\mathcal{L}_3$ form a basis of $V^*$, the first nine columns together span the nine distinct cubic monomials $\mathcal{L}_i^2\mathcal{L}_j$ with $1\leq i,j\leq3$.
The only missing cubic monomial is $\mathcal{L}_1\mathcal{L}_2\mathcal{L}_3$.
Since
\[
    z=\mathcal{L}_1-\frac{\mu}{\mu-\lambda}\mathcal{L}_2+\frac{\lambda}{\mu-\lambda}\mathcal{L}_3,
\]
the coefficient of $\mathcal{L}_1\mathcal{L}_2\mathcal{L}_3$ in $z^3$ is $-6\lambda\mu/(\mu-\lambda)^2\ne0$.
Thus the last column is independent of the first nine, proving that $\operatorname{Jac}\Phi_0(\theta_0)$ is invertible.

The polynomial map $\Psi(s,\theta)=\Phi_s(\theta)-\tfrac14\partial_x F$ satisfies
\[
    \Psi(0,\theta_0)=0,\qquad
    D_\theta\Psi(0,\theta_0)=\operatorname{Jac}\Phi_0(\theta_0).
\]
Since the latter is invertible, the implicit function theorem gives a continuously differentiable function $\theta(s)$ defined near zero such that
\[
\theta(0)=\theta_0\qquad\&\qquad
\Phi_s(\theta(s))=\tfrac14\partial_x F.
\]
This proves the claim.

It remains to integrate the resulting decomposition of the cubic polar.
Put $J_s=\sum_{i=1}^3a_i(s)\mathcal{L}_i(s)^4$.
Since $\partial_x\mathcal{L}_i(s)=1$, we have
\[
    \tfrac14\partial_x(F-J_s)=\beta(s)(z+sx)^3.
\]
For $s\ne0$, integrating with respect to $x$ gives
\[
    F(x,y,z)-J_s(x,y,z)
    =F(0,y,z)-J_s(0,y,z)+\frac{\beta(s)}{s}\bigl((z+sx)^4-z^4\bigr).
\]
Writing $H_s(y,z)=F(0,y,z)-J_s(0,y,z)$ and rearranging, we obtain
\begin{equation}\label{mov-motion}
    F=J_s+\frac{\beta(s)}{s}(z+sx)^4
    +\underbrace{H_s(y,z)-\frac{\beta(s)}{s}z^4}_{\text{remaining binary quartic}}.
\end{equation}
By construction, the coefficients of $H_s$ depend continuously on $s$.
Moreover, since $J_0=\sum_{i=1}^3a_i\mathcal{L}_i^4$, the original normal form gives
\[
    H_0(y,z)=F(0,y,z)-J_0(0,y,z)=H(y,z).
\]
Since $z^3\nmid H$ and $\beta(0)=b\ne0$, \Cref{bin-moving} ensures that the remaining binary quartic has real Waring rank at most three for all sufficiently small nonzero $s$ of the appropriate sign.
Choosing such an $s$ in \eqref{mov-motion} gives $\WaringRR(F)\leq3+1+3=7$.
\end{proof}

\begin{remark}
The use of the Hessian curve in constructing decompositions of ternary cubics dates back to De Paolis.
In modern terminology, the classical result attributed to De Paolis states that four is the unique typical real Waring rank of ternary cubics \cite[Theorem~3.1]{BBO}.
Our application requires additional control over the linear forms occurring in the decomposition, since we subsequently integrate the cubic polar.
\end{remark}

\section{Kernels of quadratic polars}\label{sec:kernels}

Let $F$ be a quartic form on $V=\RR^3$ with polarization $\mathcal{T}$.
If both alternatives in \Cref{alternative} fail, we will show in this section that $\ker\mathcal{Q}_{\mathbf{p}}\subseteq\RR\mathbf{p}$ for every nonzero $\mathbf{p}\in V$.
We first use the following case of the Gordan--Noether theorem to show that regular directions are dense.

\begin{theorem}[{Gordan--Noether \cite[Theorem~A]{BFP}}]
Let $H\in\CC[x,y,z]$ be a nonzero homogeneous polynomial of positive degree.
If $\det\Hess H\equiv0$, then the projective plane curve defined by $H$ is a cone.
Equivalently, after an invertible complex linear change of coordinates, $H$ omits a variable.
\end{theorem}

\begin{lemma}\label[lemma]{ker-regular}
Suppose $\mathcal{B}(\mathbf{p},\mathbf{u})\ne0$ for all independent $\mathbf{p},\mathbf{u}\in V$ and $F$ admits no regular trisecant.

\begin{enumerate}
\item The regular directions of \Cref{trisecant} are dense in $V$.

\item For each $\mathbf{e}\in V$ there is a sign $\sigma\in\{-1,1\}$ such that, for every $\mathbf{x}\in V$ and $s>0$,
\begin{equation}\label{ker-rule}
    \sigma\mathcal{G}_{\mathbf{e}}(\mathbf{x})>0
    \quad\Longrightarrow\quad
    \sigma\mathcal{G}_{\mathbf{e}}(\mathbf{x}+s\mathbf{e})\ge0.
\end{equation}

\item If $\mathbf{u}\in V$ satisfies $\mathcal{G}_{\mathbf{e}}(\mathbf{u})=0$ and $\nabla\mathcal{G}_{\mathbf{e}}(\mathbf{u})\ne0$, then
\begin{equation}\label{ker-crossing}
    \sigma\mathcal{G}_{\mathbf{e}}(\mathbf{e}+t\mathbf{u})\ge0
    \qquad(t\in\RR).
\end{equation}
In particular, when $\mathbf{e},\mathbf{u}$ are independent, the restriction of $\mathcal{G}_{\mathbf{e}}$ to $\spn(\mathbf{e},\mathbf{u})$ has no simple real projective root distinct from $[\mathbf{u}]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} We first show that the first partial derivatives of $F$ are linearly independent. Suppose not. Then, there exists $0\ne\mathbf{p}\in V$ such that $D_{\mathbf{p}}F=p_1F_x+p_2F_y+p_3F_z=0$.
For every $\mathbf{u}\in V$, we then have
\[
0=D_{\mathbf{u}}D_{\mathbf{p}}F(\mathbf{x})
=12\mathcal{B}(\mathbf{p},\mathbf{u})(\mathbf{x},\mathbf{x})
\]
for any $\mathbf{x}\in V$. For each \(\mathbf u\in V\), put \(M=\mathcal B(\mathbf p,\mathbf u)\). Since \(M(\mathbf x,\mathbf x)=0\) for every \(\mathbf x\in V\), symmetry gives
\[
\begin{aligned}
2M(\mathbf v,\mathbf w)
&=M(\mathbf v+\mathbf w,\mathbf v+\mathbf w)-M(\mathbf v,\mathbf v)-M(\mathbf w,\mathbf w)=0.
\end{aligned}
\]
Thus \(\mathcal B(\mathbf p,\mathbf u)=0\) for every \(\mathbf u\in V\). Choosing \(\mathbf u\) independent of \(\mathbf p\) contradicts our hypothesis.

So assume $\{F_x,F_y,F_z\}$ is a linearly independent set over $\RR$. It remains so over $\CC$. 
By the Gordan--Noether theorem for ternary forms, $\det\Hess F$ is therefore a nonzero polynomial.
Since $\Hess F(\mathbf{e})=12\mathcal{Q}_{\mathbf{e}}$, the regular directions form a nonempty Zariski open subset of $V$ and are consequently Euclidean dense.

\medskip

\textup{(ii)} Suppose first that $\mathbf{e}$ is regular and let $\sigma:=\operatorname{sgn}\mathcal{G}_{\mathbf{e}}(\mathbf{e})$.
For each $\mathbf{x}\in V$, consider the monic cubic
\[
h(t)=\frac{\mathcal{G}_{\mathbf{e}}(\mathbf{x}+t\mathbf{e})}
{\mathcal{G}_{\mathbf{e}}(\mathbf{e})}.
\]
If $\mathbf{x},\mathbf{e}$ are dependent, then $h$ is the cube of a linear polynomial. If they were independent, then three distinct real roots of $h$ would give a regular trisecant which we know cannot happen.
In either case, $h$ has a repeated real root or a pair of nonreal conjugate roots.
Thus we can write
\[
h(t)=(t-a)\bigl((t-b)^2+c^2\bigr)
\]
for some $a,b,c\in\RR$.
If $h(0)>0$ then $a<0$ and whence $h(s)\geq0$ for every $s>0$.
This proves \eqref{ker-rule} for regular directions.

For each $\sigma\in\{-1,1\}$, let $E_\sigma$ be the set of directions satisfying \eqref{ker-rule} with this sign.
Each $E_\sigma$ is closed in $V$.
By part \textup{(i)}, the closed set $E_1\cup E_{-1}$ contains a dense subset of $V$ and hence equals $V$.

\medskip

\textup{(iii)} Fix $\mathbf{e}\in V$ and put $H=\sigma\mathcal{G}_{\mathbf{e}}$, with $\sigma$ as in part~\textup{(ii)}.
Suppose that $H(\mathbf{e}+t\mathbf{u})<0$ for some $t\ne0$.
By continuity, $H(\mathbf{e}+\mathbf{x})<0$ for every $\mathbf{x}$ sufficiently close to $t\mathbf{u}$.
Applying \eqref{ker-rule}'s contrapositive with $s=1$, we get $H(\mathbf{x})\leq0=H(t\mathbf{u})$
throughout this neighborhood.
Thus $H$ attains a local maximum at $t\mathbf{u}$, contradicting $\nabla H(t\mathbf{u})=t^2\nabla H(\mathbf{u})\ne0$.
This proves \eqref{ker-crossing} for $t\ne0$ and hence for $t=0$ by continuity.

Finally, if $\mathbf{e},\mathbf{u}$ are independent, every point of $\PP(\spn(\mathbf{e},\mathbf{u}))$ other than $[\mathbf{u}]$ has the form $[\mathbf{e}+t\mathbf{u}]$ for some $t\in\RR$.
Since the polynomial $t\mapsto H(\mathbf{e}+t\mathbf{u})$ is nonnegative, every real root has even multiplicity unless the polynomial vanishes identically.
In either case, there is no simple real projective root distinct from $[\mathbf{u}]$.
\end{proof}

\begin{lemma}\label[lemma]{ker-semi}
Under the hypotheses of \Cref{ker-regular}, if $\mathbf{p},\mathbf{u}\in V$ satisfy $\mathcal{Q}_{\mathbf{p}}\mathbf{u}=0$, then $\mathcal{B}(\mathbf{p},\mathbf{u})$ is semidefinite.
\end{lemma}

\begin{proof}
Suppose not and that $M=\mathcal{B}(\mathbf{p},\mathbf{u})$ is indefinite and let $q(\mathbf{x})=M(\mathbf{x},\mathbf{x})$.
Then $\mathbf{p},\mathbf{u}\ne0$ and $M\mathbf{p}=\mathcal{Q}_{\mathbf{p}}\mathbf{u}=0$ by symmetry.
Since $\dim V=3$, the two nonzero eigenvalues of $M$ have opposite signs and $\ker M=\RR\mathbf{p}$.
Rescaling the corresponding eigenvectors gives a basis $\mathbf{p},\mathbf{a},\mathbf{b}$ in which $M=\operatorname{diag}(0,1,-1)$.

Choose $\sigma$ as in \eqref{ker-rule} for $\mathbf{e}=\mathbf{u}$ and let $H(\mathbf{x})$ be $\sigma$ times the determinant of $\mathcal{B}(\mathbf{u},\mathbf{x})$ in this basis.
Since a change of basis multiplies the determinant by a positive square, \eqref{ker-rule} gives
\[
    H(\mathbf{x})>0\quad\Longrightarrow\quad H(\mathbf{x}+s\mathbf{u})\ge0
    \qquad(s>0).
\]
Write $\mathbf{x}=x\mathbf{p}+y\mathbf{a}+z\mathbf{b}$, so $q(\mathbf{x})=y^2-z^2$.
By symmetry, $\mathcal{B}(\mathbf{u},\mathbf{x})(\mathbf{p},\mathbf{v})=M(\mathbf{x},\mathbf{v})$ for every $\mathbf{v}\in V$, giving the first row $(0,y,-z)$.
Replacing $\mathbf{x}$ by $\mathbf{x}+r\mathbf{p}$ adds $rM$ to the matrix, so for some $A,B,C\in\RR$ independent of $r$,
\begin{equation}\label{ker-slope}
\begin{aligned}
H(\mathbf{x}+r\mathbf{p})
&=\sigma\det\begin{pmatrix}
0&y&-z\\
y&A+r&B\\
-z&B&C-r
\end{pmatrix}=\sigma\bigl(-(C-r)y^2-2Byz-(A+r)z^2\bigr)\\
& = \sigma(\underbrace{-C y^2-2 B y z-A z^2}_{\operatorname{det} \mathcal{B}(\mathbf{u}, \mathbf{x})}+r \underbrace{\left(y^2-z^2\right)}_{q(\mathbf{x})})= H(\mathbf{x})+\sigma r q(\mathbf{x})
\end{aligned}
\end{equation}

We claim that for every $\mathbf{x}\in V$, the function $t\mapsto q(\mathbf{x}+t\mathbf{u})$ cannot take both signs.
Otherwise, choose $t_1<t_2$ at which its values have opposite signs.
Let $\mathbf{v}_i=\mathbf{x}+t_i\mathbf{u}$ for $i=1,2$, so that $q(\mathbf{v}_1)q(\mathbf{v}_2)<0$.
Taking $r=\sigma Rq(\mathbf{v}_1)$ in \eqref{ker-slope} for $R\in \RR$ gives
\[
\begin{aligned}
H(\mathbf{v}_1+r\mathbf{p})
=H(\mathbf{v}_1)+Rq(\mathbf{v}_1)^2
\qquad\&\qquad
H(\mathbf{v}_2+r\mathbf{p})
=H(\mathbf{v}_2)+Rq(\mathbf{v}_1)q(\mathbf{v}_2).
\end{aligned}
\]
As $R\to+\infty$, the first expression tends to $+\infty$ and the second to $-\infty$.
Thus, for sufficiently large $R$, we have
\[
    H(\mathbf{v}_1+r\mathbf{p})>0
    \qquad\&\qquad
    H(\mathbf{v}_2+r\mathbf{p})<0.
\]
Since $\mathbf{v}_2+r\mathbf{p}=\mathbf{v}_1+r\mathbf{p}+(t_2-t_1)\mathbf{u}$ and $t_2-t_1>0$, this contradicts \eqref{ker-rule}.

Now that we know $t\mapsto q(\mathbf{x}+t\mathbf{u})$ only takes one sign, expand
\[
q(\mathbf{x}+t\mathbf{u})
=q(\mathbf{x})+2tM(\mathbf{x},\mathbf{u})+t^2q(\mathbf{u}).
\]
If $q(\mathbf{u})\ne0$, one can choose $\mathbf{x}$ with $q(\mathbf{x})$ of the opposite sign and then the values at $t=0$ and at sufficiently large $t$ would then have opposite signs.
Thus we must have $q(\mathbf{u})=0$ and the displayed polynomial is affine in $t$.
Since every nonconstant affine function takes both signs, $M(\mathbf{x},\mathbf{u})=0$ for every $\mathbf{x}\in V$.

Hence $\mathbf{u}=\alpha\mathbf{p}$ for some $\alpha\ne0$, and \eqref{ker-slope} becomes $H(\mathbf{x}+t\mathbf{u})=H(\mathbf{x})+\sigma\alpha t q(\mathbf{x})$.
By indefiniteness, we may choose $\mathbf{x}$ with $\sigma\alpha q(\mathbf{x})<0$.
This affine function crosses from positive to negative as $t$ increases, contradicting \eqref{ker-rule}.
\end{proof}

The next lemma holds without the hypotheses of \Cref{ker-regular}.

\begin{lemma}\label[lemma]{polar-cofactor}
Let $M,N$ be real symmetric $3\times3$ matrices and let $0\ne\mathbf{y}\in\ker M$.
For some $c=c(M,\mathbf{y})\in\RR$, nonzero exactly when $\rank M=2$, we have
\begin{equation}\label{ker-jets}
    \operatorname{adj}(M)=c\mathbf{y}\mathbf{y}^{\mathsf T},
    \qquad
    [t]\det(M+tN)=cN(\mathbf{y},\mathbf{y}).
\end{equation}
Here $[t]$ denotes the coefficient of $t$ and $N(\mathbf{y},\mathbf{y})=\mathbf{y}^{\mathsf T}N\mathbf{y}$.

In particular, if $\mathbf{e},\mathbf{u},\mathbf{p}\in V$ satisfy $\mathbf{p}\ne0$ and $\mathcal{B}(\mathbf{e},\mathbf{u})\mathbf{p}=0$, then
\[
    D_{\mathbf{v}}\mathcal{G}_{\mathbf{e}}(\mathbf{u})
    =c\mathcal{Q}_{\mathbf{p}}(\mathbf{e},\mathbf{v})
    \qquad(\mathbf{v}\in V),
\]
where $c\ne0$ exactly when $\rank\mathcal{B}(\mathbf{e},\mathbf{u})=2$.
\end{lemma}

\begin{proof}
The adjugate $\operatorname{adj}(M)$ is the transpose of the cofactor matrix.
If $\rank M<2$, all $2\times2$ minors vanish and $\operatorname{adj}(M)=0$.
Otherwise $\operatorname{adj}(M)$ is nonzero and symmetric, and
\[
    M\operatorname{adj}(M)=(\det M)I=0
    \quad\Longrightarrow\quad
    \operatorname{im}\operatorname{adj}(M)=\ker M=\RR\mathbf{y}.
\]
Symmetry now gives $\operatorname{adj}(M)=c\mathbf{y}\mathbf{y}^{\mathsf T}$ for some $c\ne0$.
Expanding by cofactors and using cyclicity of the trace gives
\[
    [t]\det(M+tN)
    =\operatorname{tr}\bigl(\operatorname{adj}(M)N\bigr)
    =c\operatorname{tr}(\mathbf{y}\mathbf{y}^{\mathsf T}N)
    =c\mathbf{y}^{\mathsf T}N\mathbf{y}.
\]
For the last assertion take $M=\mathcal{B}(\mathbf{e},\mathbf{u})$, $N=\mathcal{B}(\mathbf{e},\mathbf{v})$ and $\mathbf{y}=\mathbf{p}$.
Then $[t]\det(M+tN)=D_{\mathbf{v}}\mathcal{G}_{\mathbf{e}}(\mathbf{u})$ and $N(\mathbf{p},\mathbf{p})=\mathcal{Q}_{\mathbf{p}}(\mathbf{e},\mathbf{v})$ by symmetry of $\mathcal{T}$.
\end{proof}

\begin{proposition}\label[proposition]{ker-radial}
If neither alternative in \Cref{alternative} holds, then $\ker\mathcal{Q}_{\mathbf{p}}\subseteq\RR\mathbf{p}$ for every nonzero $\mathbf{p}\in V$.
Furthermore, $\mathcal{Q}_{\mathbf{p}}$ is invertible whenever $F(\mathbf{p})\ne0$, and no real line section of $F$ vanishes identically or has a real root of multiplicity at least three.
\end{proposition}

\begin{proof}
We assume that $\mathcal{B}(\mathbf{p},\mathbf{u})\ne0$ for independent $\mathbf{p},\mathbf{u}\in V$ and that $F$ admits no regular trisecant.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=\medskipamount]
\item \textbf{Claim.} For every $0\ne\mathbf{p}\in V$,
\begin{equation}\label{ker-trace}
    \mathcal{B}(\mathbf{p},\mathbf{v})=0\ \Longrightarrow\ \mathbf{v}=0
    \qquad\&\qquad
    \dim\ker\mathcal{Q}_{\mathbf{p}}\leq1.
\end{equation}

\begin{quote}
Define the linear functional $\tau_{\mathbf{p}}(\mathbf{v})=\operatorname{tr}\mathcal{B}(\mathbf{p},\mathbf{v})$.
For $\mathbf{v}\in\ker\mathcal{Q}_{\mathbf{p}}$, the form $\mathcal{B}(\mathbf{p},\mathbf{v})$ is semidefinite by \Cref{ker-semi}, so it vanishes if its trace is zero.
Since $\mathcal{B}(\mathbf{p},\mathbf{v})\mathbf{p}=\mathcal{Q}_{\mathbf{p}}\mathbf{v}$, we obtain
\[
    \ker\mathcal{Q}_{\mathbf{p}}\cap\ker\tau_{\mathbf{p}}
    =\{\mathbf{v}\in V:\mathcal{B}(\mathbf{p},\mathbf{v})=0\}
    \subseteq\RR\mathbf{p}.
\]
If $\mathcal{Q}_{\mathbf{p}}=0$, this would give $\ker\tau_{\mathbf{p}}\subseteq\RR\mathbf{p}$, contrary to $\dim\ker\tau_{\mathbf{p}}\geq2$.
Thus $\mathcal{B}(\mathbf{p},\mathbf{p})=\mathcal{Q}_{\mathbf{p}}\ne0$, so the displayed intersection is trivial.
In particular, $\tau_{\mathbf{p}}$ is injective on $\ker\mathcal{Q}_{\mathbf{p}}$, proving \eqref{ker-trace}.
\end{quote}

\item \textbf{Claim.} Suppose $\mathbf{p},\mathbf{u}$ are independent and $\mathcal{Q}_{\mathbf{p}}\mathbf{u}=0$.
Put $M=\mathcal{B}(\mathbf{p},\mathbf{u})$ and $K=\ker M$.
For every $\mathbf{e}\in K$, the polynomial
\[
    h_{\mathbf{e}}(t)=\mathcal{G}_{\mathbf{e}}(\mathbf{e}+t\mathbf{u})
\]
cannot take both positive and negative values.

\begin{quote}
Since $M\mathbf{p}=\mathcal{Q}_{\mathbf{p}}\mathbf{u}=0$, we have $\mathbf{p}\in K$.
For $\mathbf{e}\in K$, symmetry gives $\mathcal{B}(\mathbf{e},\mathbf{u})\mathbf{p}=M\mathbf{e}=0$, so $\mathcal{B}(\mathbf{e},\mathbf{u})$ has rank at most two.
To see that equality holds somewhere on $K$, recall that $M\ne0$.
If $\rank M=2$, take $\mathbf{e}=\mathbf{p}$.
If $\rank M=1$, then $\dim K=2$, so we may choose $0\ne\mathbf{e}\in K\cap\ker\tau_{\mathbf{u}}$.
Then $\mathcal{B}(\mathbf{e},\mathbf{u})$ is nonzero by \eqref{ker-trace} and has trace zero, so it has eigenvalues of both signs and hence rank two.

Since some $2\times2$ minor is a nonzero polynomial on $K$ and $\mathbf{p}\in K\setminus\RR\mathbf{u}$, the conditions $\rank\mathcal{B}(\mathbf{e},\mathbf{u})=2$ and $\mathbf{e}\notin\RR\mathbf{u}$ hold simultaneously on a dense open subset of $K$.
For such $\mathbf{e}$, \Cref{polar-cofactor} gives
\[
    D_{\mathbf{v}}\mathcal{G}_{\mathbf{e}}(\mathbf{u})
    =c\mathcal{Q}_{\mathbf{p}}(\mathbf{e},\mathbf{v})
    \qquad(\mathbf{v}\in V),\qquad c\ne0.
\]
Since $\ker\mathcal{Q}_{\mathbf{p}}=\RR\mathbf{u}$ by \eqref{ker-trace}, $\mathbf{u}$ is a smooth zero of $\mathcal{G}_{\mathbf{e}}$.
By \eqref{ker-crossing}, $h_{\mathbf{e}}$ cannot take both signs.
This extends to all of $K$ by continuity, since opposite signs at two fixed values of $t$ would persist under small perturbations of $\mathbf{e}$ in $K$.
\end{quote}

\item \textbf{Claim.} Under the hypotheses of part~\textup{(ii)}, $F$ vanishes identically on $\spn(\mathbf{p},\mathbf{u})$.

\begin{quote}
Put $\mathbf{e}_s=\mathbf{p}+s\mathbf{u}$.
Whenever $\mathbf{e}_s\in K$, symmetry gives
\[
    \mathcal{B}(\mathbf{e}_s,\mathbf{p})\mathbf{u}=M\mathbf{e}_s=0,
    \qquad h_{\mathbf{e}_s}(-s)=\mathcal{G}_{\mathbf{e}_s}(\mathbf{p})=0.
\]
By part~\textup{(ii)}, $h_{\mathbf{e}_s}$ has a local extremum at $-s$.
For sufficiently small such $s$, the matrix $\mathcal{B}(\mathbf{e}_s,\mathbf{p})$ has rank two, since a nonzero $2\times2$ minor of $\mathcal{Q}_{\mathbf{p}}$ remains nonzero.
Hence \Cref{polar-cofactor} gives
\[
\begin{aligned}
    0=h_{\mathbf{e}_s}'(-s)
    &=D_{\mathbf{u}}\mathcal{G}_{\mathbf{e}_s}(\mathbf{p})=c_s\mathcal{Q}_{\mathbf{u}}(\mathbf{e}_s,\mathbf{u})=c_s\bigl(M(\mathbf{u},\mathbf{u})+sF(\mathbf{u})\bigr),
    \qquad c_s\ne0.
\end{aligned}
\]
Taking $s=0$ gives $M(\mathbf{u},\mathbf{u})=0$.
Since $M$ is semidefinite by \Cref{ker-semi}, we obtain $M\mathbf{u}=\mathcal{Q}_{\mathbf{u}}\mathbf{p}=0$.
Thus $\mathbf{u}\in K$, so $\mathbf{e}_s\in K$ for every $s$.
Taking any sufficiently small nonzero $s$ in the same identity now gives $F(\mathbf{u})=0$.
Interchanging $\mathbf{p}$ and $\mathbf{u}$ gives $F(\mathbf{p})=0$.
Since $\mathcal{Q}_{\mathbf{p}}\mathbf{u}=\mathcal{Q}_{\mathbf{u}}\mathbf{p}=0$, all three mixed coefficients vanish, giving
\[
F(x\mathbf{p}+y\mathbf{u})=x^4F(\mathbf{p})+y^4F(\mathbf{u})=0.
\]
\end{quote}

\item \textbf{Claim.} No real line section of $F$ vanishes identically or has a real root of multiplicity at least three.

\begin{quote}
Suppose otherwise and let $P$ be the corresponding plane.
We show that in either case there exists $0\ne\mathbf{e}\in P$ such that
\[
\mathcal{Q}_{\mathbf{e}}\mathbf{e}=0\qquad\&
\qquad \mathcal{Q}_{\mathbf{e}}|_{P\times P}=0.
\]

\smallskip
\noindent\textup{(a)} Suppose $F|_P\equiv0$.
By polarization, $\mathcal{T}$ vanishes on $P^4$, so $\mathcal{Q}_{\mathbf{e}}|_{P\times P}=0$ for every $\mathbf{e}\in P$.
Choose $\mathbf{n}\notin P$ and consider the binary cubic
\[
    h\colon P\longrightarrow\RR,
    \qquad \mathbf{e}\longmapsto\mathcal{T}(\mathbf{e},\mathbf{e},\mathbf{e},\mathbf{n}).
\]
Since $h(-\mathbf{e})=-h(\mathbf{e})$, continuity guarantees a zero $\mathbf{e}$ of $h$ on the unit circle in $P$.
For this choice of $\mathbf{e}$, we have
\[
    \mathcal{Q}_{\mathbf{e}}(\mathbf{e},\mathbf{v})=0
    \quad(\mathbf{v}\in P)
    \qquad\&\qquad
    \mathcal{Q}_{\mathbf{e}}(\mathbf{e},\mathbf{n})=h(\mathbf{e})=0.
\]
Since $V=P\oplus\RR\mathbf{n}$, it follows that $\mathcal{Q}_{\mathbf{e}}\mathbf{e}=0$.

\smallskip
\noindent\textup{(b)} Suppose $F|_P\not\equiv0$ has a real root of multiplicity at least three.
By \Cref{line-section}, we may choose a basis $\mathbf{e},\mathbf{v}$ of $P$ such that $y^3\mid F(x\mathbf{e}+y\mathbf{v})$.
The vanishing of the coefficients of $x^4,x^3y,x^2y^2$ gives
\[
    \mathcal{Q}_{\mathbf{e}}(\mathbf{e},\mathbf{e})
    =\mathcal{Q}_{\mathbf{e}}(\mathbf{e},\mathbf{v})
    =\mathcal{Q}_{\mathbf{e}}(\mathbf{v},\mathbf{v})=0,
\]
so $\mathcal{Q}_{\mathbf{e}}|_{P\times P}=0$.

\medskip 

Consequently, for every $\mathbf{w}\in P$, the linear form $\mathcal{Q}_{\mathbf{e}}(\mathbf{w},-)$ belongs to the annihilator $P^\circ=\{\ell\in V^*:\ell(\mathbf{v})=0\text{ for all }\mathbf{v}\in P\}$.

Since $\dim P=2$ and $\dim P^\circ=1$, we know $\mathcal{Q}_{\mathbf{e}}|_P\colon P\longrightarrow P^\circ$ cannot be injective.
Thus there exists $0\ne\mathbf{w}\in P\cap\ker\mathcal{Q}_{\mathbf{e}}$.
If $\mathbf{e},\mathbf{w}$ were independent, part~\textup{(iii)} would give $F|_P\equiv0$ since $P=\spn(\mathbf{e},\mathbf{w})$ and we cannot have this by assumption. 
So $\mathbf{w}=\alpha\mathbf{e}$ for some $\alpha\ne0$, and
\[
    0=\mathcal{Q}_{\mathbf{e}}\mathbf{w}
    =\alpha\mathcal{Q}_{\mathbf{e}}\mathbf{e}
    \quad\Longrightarrow\quad
    \mathcal{Q}_{\mathbf{e}}\mathbf{e}=0.
\]

\smallskip
In either case, applying \Cref{ker-semi} with $\mathbf{p}=\mathbf{u}=\mathbf{e}$ shows that $\mathcal{Q}_{\mathbf{e}}=\mathcal{B}(\mathbf{e},\mathbf{e})$ is semidefinite.
Since $\mathcal{Q}_{\mathbf{e}}$ is semidefinite, orthogonal diagonalization gives $\mathcal{Q}_{\mathbf{e}}=\pm A^{\mathsf T}A$ for some real matrix $A$.
Thus, for every $\mathbf{v}\in P$, we get
\[
0=\mathcal{Q}_{\mathbf{e}}(\mathbf{v},\mathbf{v})
=\pm\|A\mathbf{v}\|^2
\quad\Longrightarrow\quad
A\mathbf{v}=0
\quad\Longrightarrow\quad
\mathcal{Q}_{\mathbf{e}}\mathbf{v}=0.
\]
Thus $P\subseteq\ker\mathcal{Q}_{\mathbf{e}}$, giving $\dim\ker\mathcal{Q}_{\mathbf{e}}\geq2$, contrary to \eqref{ker-trace}.
\end{quote}

\item \textbf{Claim.} For every $0\ne\mathbf{p}\in V$, we have $\ker\mathcal{Q}_{\mathbf{p}}\subseteq\RR\mathbf{p}$, and $\mathcal{Q}_{\mathbf{p}}$ is invertible whenever $F(\mathbf{p})\ne0$.

\begin{quote}
A vector in $\ker\mathcal{Q}_{\mathbf{p}}$ independent of $\mathbf{p}$ would give an identically zero line section by part~\textup{(iii)}, contrary to part~\textup{(iv)}.
If $F(\mathbf{p})=\mathcal{Q}_{\mathbf{p}}(\mathbf{p},\mathbf{p})\ne0$, then $\mathbf{p}\notin\ker\mathcal{Q}_{\mathbf{p}}$, so the kernel is trivial.
\end{quote}
\end{enumerate}
\end{proof}

\section{A special line from Klein's formula}\label{sec:spin}

\begin{definition}\label[definition]{spin-special}
Let $F$ be the diagonal of a symmetric four-linear form $\mathcal{T}$ on $V$.
A real projective line $\PP(P)$ is \emph{special} for $\mathcal{T}$ if the plane $P\subset V$ has a basis $\mathbf{p},\mathbf{q}$ satisfying one of the following conditions.
\begin{enumerate}
    \item $y^3\mid F(x\mathbf{p}+y\mathbf{q})$.
    \item $F(x\mathbf{p}+y\mathbf{q})=(x^2+y^2)^2$ for all $x,y\in\RR$.
\end{enumerate}
By \Cref{line-section}, condition~\textup{(i)} amounts to $\mathcal{Q}_{\mathbf{p}}|_{P\times P}=0$.
This includes the zero section.
\end{definition}

\begin{definition}\label[definition]{spin-field}
Let $C\subset\PP^2_{\CC}$ be a smooth plane curve defined over $\RR$.
A \emph{real flex} is a point of $C(\RR)$ at which the tangent line meets $C$ with multiplicity at least three.
A \emph{solitary bitangent} is a real line tangent to $C$ at two nonreal conjugate points.
\end{definition}

We use Klein's formula to obtain one of these two configurations for a generic quartic.
The genericity statement will then let us approximate an arbitrary quartic.

\begin{theorem}[{Klein's formula \cite[Theorem~I and Corollary~2.2]{RongaKlein}}]\label[theorem]{spin-zero}
For a generic smooth real projective plane curve $C$ of degree $d\geq 3$, the numbers $f_C$ of real flexes and $b_C$ of solitary bitangents satisfy
\[
    f_C+2b_C=d(d-2).
\]
Here the generic curves are parametrized by a nonempty Zariski open subset of the projective space of degree-$d$ equations.
\end{theorem}

\begin{lemma}\label[lemma]{spin-model}
Let $F\in\RR[x,y,z]_4$ define a generic smooth real plane curve $C$.
There is an orthonormal pair $\mathbf{p},\mathbf{q}\in V$ for which
\begin{equation}\label{spin-exp}
    y^3\mid F(x\mathbf{p}+y\mathbf{q})
    \quad\text{or}\quad
    F(x\mathbf{p}+y\mathbf{q})=\varepsilon(ax^2+by^2)^2,
\end{equation}
where $\varepsilon\in\{-1,1\}$ and $0<a\leq b$ in the second case.
\end{lemma}

\begin{proof}
By \Cref{spin-zero}, $f_C+2b_C=8$, so $C$ has a real flex or a solitary bitangent.

At a real flex point, choose a unit length representative $\mathbf{p}\in V$.
Let $P\subset V$ be the plane whose projectivization is the tangent line and complete $\mathbf{p}$ to an orthonormal basis $\mathbf{p},\mathbf{q}$ of $P$.
The point $[1:0]$ is a root of multiplicity at least three of the line section, so $y^3\mid F(x\mathbf{p}+y\mathbf{q})$.

Now let $\PP(P)$ be a solitary bitangent.
In an orthonormal basis $\mathbf{u},\mathbf{v}$ of $P$, the two conjugate nonreal points of tangency have coordinates $[r+is:1]$ and $[r-is:1]$ for some $r,s\in\RR$ with $s\ne0$.
The section is nonzero because a smooth plane quartic cannot contain a line\footnote{Otherwise, we could write $F=LG$ with $L$ linear and $G$ cubic. By B\'ezout's theorem, there is a common zero $\mathbf{p}$ of $L$ and $G$ over $\CC$. Then $\nabla F(\mathbf{p})=G(\mathbf{p})\nabla L(\mathbf{p})+L(\mathbf{p})\nabla G(\mathbf{p})=0$, contradicting smoothness.}.
Each tangent point contributes at least two to the degree, so these two points account for all four roots.
Consequently, for some $c\in\RR\setminus\{0\}$,
\begin{equation}\label{spin-rotation}
    F(x\mathbf{u}+y\mathbf{v})
    =c\bigl((x-ry)^2+s^2y^2\bigr)^2.
\end{equation}
The quadratic form
\[
    f(x,y)=\sqrt{|c|}\,\bigl((x-ry)^2+s^2y^2\bigr)
\]
is positive definite because its two squares vanish simultaneously only at the origin.

By the spectral theorem, there is an orthonormal basis $\mathbf{p},\mathbf{q}$ of $P$ in which this quadratic form is diagonal with eigenvalues $0<a\leq b$.
Consequently,
\[
F(x\mathbf{p}+y\mathbf{q})
=\varepsilon(ax^2+by^2)^2,
\qquad\text{where } \varepsilon=\operatorname{sgn}(c),
\]
as desired.
\end{proof}

\begin{theorem}\label[theorem]{spin-line}
Let $F$ be any quartic form on $V$ with polarization $\mathcal{T}$.
Then either $\mathcal{T}$ or $-\mathcal{T}$ has a special line.
\end{theorem}

\begin{proof}
The coefficient space is $\Sym^4(V^*)\cong\RR[x,y,z]_4\cong\RR^{15}$.
By \Cref{spin-zero} the generic smooth equations contain a nonempty Zariski open subset of this space.
Since a nonzero real polynomial cannot vanish on a Euclidean open ball, we may choose generic smooth quartics $\{F_j\}_{j\in\mathbb{N}}$ with $F_j\to F$ coefficientwise.
For each $j$ choose $\mathbf{p}_j,\mathbf{q}_j$ as in \Cref{spin-model}.
The set of orthonormal pairs
\[
\bigl\{(\mathbf{p},\mathbf{q})\in V^2:
\|\mathbf{p}\|=\|\mathbf{q}\|=1,\ 
\mathbf{p}\cdot\mathbf{q}=0\bigr\}
\]
is closed and bounded, hence compact.
Passing to a subsequence, we obtain an orthonormal pair $(\mathbf{p},\mathbf{q})$ with $(\mathbf{p}_j,\mathbf{q}_j)\longrightarrow(\mathbf{p},\mathbf{q})$ and $F_j(x\mathbf{p}_j+y\mathbf{q}_j)\longrightarrow F(x\mathbf{p}+y\mathbf{q})$ coefficientwise.
All these binary sections lie in the closed set
\[
y^3\RR[x,y]_1
\ \cup\
\bigcup_{\varepsilon=\pm1}
\bigl\{\varepsilon(ax^2+by^2)^2:0\leq a\leq b\bigr\}.
\]
Indeed, the first set is a linear subspace, and for either fixed sign the parameters of a square $H$ are recovered continuously as
\[
a=\sqrt{|H(1,0)|},\qquad b=\sqrt{|H(0,1)|}.
\]
If a sequence in one of the two square families converges, the parameters therefore converge and retain the inequalities $0\leq a\leq b$.
Each family is closed, and so is the finite union.

If the limiting section is divisible by $y^3$, we have case~\textup{(i)} of \Cref{spin-special}.
This includes the squares with $a=0$.
In every remaining case $0<a\leq b$, so
\[
    \varepsilon F\left(\frac{x}{\sqrt a}\mathbf{p}
                        +\frac{y}{\sqrt b}\mathbf{q}\right)
    =(x^2+y^2)^2.
\]
The rescaled basis therefore gives case~\textup{(ii)} for $\varepsilon\mathcal{T}$.
\end{proof}

\section{A regular trisecant from a square section}\label{sec:inc}

\begin{proposition}\label[proposition]{inc-trisecant}
Let $P\subset V$ be a plane with a basis $\mathbf{p},\mathbf{q}$ such that $F(x\mathbf{p}+y\mathbf{q})=(x^2+y^2)^2$.

\noindent If $\mathcal{Q}_{\mathbf{e}}$ is nonsingular for every nonzero $\mathbf{e}\in P$, then $F$ admits a regular trisecant.
\end{proposition}

\begin{proof}
Choose $\mathbf{n}\notin P$ and write $\mathbf{x}=x\mathbf{p}+y\mathbf{q}$.
By multilinear and symmetry of $\mathcal{T}$, we get\footnote{More precisely, we use \Cref{polar-line} and get
\[
\begin{aligned}
    4\langle\mathbf{x}^3(\alpha\mathbf{p}+\beta\mathbf{q})\rangle
    &=[t]F\bigl(\mathbf{x}+t(\alpha\mathbf{p}+\beta\mathbf{q})\bigr)
    =[t]\bigl((x+t\alpha)^2+(y+t\beta)^2\bigr)^2
    =[t]\bigl(x^2+y^2+2t(\alpha x+\beta y)+t^2(\alpha^2+\beta^2)\bigr)^2
    =4(x^2+y^2)(\alpha x+\beta y).
\end{aligned}
\]}
\[
\langle\mathbf{x}^3(\alpha\mathbf{p}+\beta\mathbf{q})\rangle
=(x^2+y^2)(\alpha x+\beta y).
\]
Let $h(x,y)=\langle\mathbf{x}^3\mathbf{n}\rangle$ and let $\Delta=\partial_x^2+\partial_y^2$.
Since $h$ is a homogeneous cubic, $\Delta h$ is a linear form.
Choose $\alpha,\beta\in\RR$ such that $\Delta h=8(\alpha x+\beta y)$.
Direct differentiation also gives $\Delta\bigl((x^2+y^2)(\alpha x+\beta y)\bigr)
=8(\alpha x+\beta y)$.
Replacing $\mathbf{n}$ by $\mathbf{n}-\alpha\mathbf{p}-\beta\mathbf{q}$ replaces $h$ by
\[
    h(x,y)-(x^2+y^2)(\alpha x+\beta y),
\]
whose Laplacian vanishes.
Thus we may assume that $h$ is harmonic, that is, $\Delta h=0$.
Writing $h(x,y)=ax^3+bx^2y+cxy^2+dy^3$, we obtain $0=\Delta h=(6a+2c)x+(2b+6d)y$.
So $c=-3a,b=-3d$, and
\[
h(x,y)=a(x^3-3xy^2)-d(3x^2y-y^3).
\]

Since $x^3-3xy^2$ and $3x^2y-y^3$ are the real and imaginary parts of $(x+iy)^3$, respectively, one can find a rotation of $\mathbf{p},\mathbf{q}$ so that $h(x,y)=\kappa (3x^2y-y^3)$ for $\kappa\in\RR$. 

Set $m=\langle\mathbf{p},\mathbf{p},\mathbf{n},\mathbf{n}\rangle$ and $s=\langle\mathbf{p},\mathbf{q},\mathbf{n},\mathbf{n}\rangle$.
Comparing coefficients in $F|_P$ and $h$, the matrix of $\mathcal{B}(\mathbf{p},\mathbf{x})$ in the basis $\mathbf{p},\mathbf{q},\mathbf{n}$ is
\[
    \begin{pmatrix}
        \langle\mathbf{p},\mathbf{x},\mathbf{p},\mathbf{p}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{p},\mathbf{q}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{p},\mathbf{n}\rangle\\
        \langle\mathbf{p},\mathbf{x},\mathbf{q},\mathbf{p}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{q},\mathbf{q}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{q},\mathbf{n}\rangle\\
        \langle\mathbf{p},\mathbf{x},\mathbf{n},\mathbf{p}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{n},\mathbf{q}\rangle &
        \langle\mathbf{p},\mathbf{x},\mathbf{n},\mathbf{n}\rangle
    \end{pmatrix}
    =
    \begin{pmatrix}
        x & y/3 & \kappa y\\
        y/3 & x/3 & \kappa x\\
        \kappa y & \kappa x & mx+sy
    \end{pmatrix}.
\]

Subtracting $3\kappa$ times the second row from the third gives
\[
    \begin{pmatrix}
        x & y/3 & \kappa y\\
        y/3 & x/3 & \kappa x\\
        0 & 0 & (m-3\kappa^2)x+sy
    \end{pmatrix}.
\]
Consequently, taking determinant gives, for some $c\in\RR\setminus\{0\}$,
\begin{equation}\label{inc-factor}
    \mathcal{G}_{\mathbf{p}}(\mathbf{x})
    =c(3x^2-y^2)\bigl((m-3\kappa^2)x+sy\bigr).
\end{equation}
Since $\mathcal{G}_{\mathbf{p}}(\mathbf{p})=\det\mathcal{Q}_{\mathbf{p}}\ne0$, we have $m-3\kappa^2\ne0$.
Thus \eqref{inc-factor} has three distinct real projective roots unless $m-3\kappa^2\pm\sqrt3\,s=0$.
At $(x,y)=(1,\pm\sqrt3)$ the first two rows are nonzero and proportional, while the third row vanishes precisely when $m-3\kappa^2\pm\sqrt3\,s=0$.
Hence
\[
m-3\kappa^2\pm\sqrt3\,s=0
\quad\Longleftrightarrow\quad
\rank\mathcal{B}(\mathbf{p},\mathbf{p}\pm\sqrt3\,\mathbf{q})=1.
\]

Recall that a rotation of the basis through an angle $\theta$ rotates the argument of $(x+iy)^3$ through $3\theta$.
Consequently, a rotation through $2\pi/3$ preserves both $F|_P$ and $h$.
Consider the three successive images of $\mathbf{p}$ under this rotation,
\[
    \mathbf{e}_1=\mathbf{p}\qquad\&\qquad
    \mathbf{e}_2=-\tfrac12\mathbf{p}+\tfrac{\sqrt3}{2}\mathbf{q}\qquad\&\qquad
    \mathbf{e}_3=-\tfrac12\mathbf{p}-\tfrac{\sqrt3}{2}\mathbf{q}.
\]
Since $[\mathbf{e}_2]=[\mathbf{p}-\sqrt3\,\mathbf{q}]$ and $[\mathbf{e}_3]=[\mathbf{p}+\sqrt3\,\mathbf{q}]$, these are precisely the two roots of the quadratic factor in \eqref{inc-factor}.
Applying the same argument in each rotated basis, we obtain that for every permutation $(i,j,k)$ of $(1,2,3)$, the cubic $\mathcal{G}_{\mathbf{e}_i}|_P$ has roots $[\mathbf{e}_j]$ and $[\mathbf{e}_k]$.
Moreover, by the preceding rank criterion, it has three distinct real projective roots if and only if $\rank\mathcal{B}(\mathbf{e}_i,\mathbf{e}_j)=\rank\mathcal{B}(\mathbf{e}_i,\mathbf{e}_k)=2$.

It remains to show that this occurs for at least one $i$.
Since $\mathbf{e}_1+\mathbf{e}_2+\mathbf{e}_3=0$, bilinearity gives
\[
\begin{aligned}
\mathcal{B}(\mathbf{e}_i,\mathbf{e}_j)+\mathcal{B}(\mathbf{e}_i,\mathbf{e}_k)
=\mathcal{B}(\mathbf{e}_i,\mathbf{e}_j+\mathbf{e}_k)
=-\mathcal{B}(\mathbf{e}_i,\mathbf{e}_i)
=-\mathcal{Q}_{\mathbf{e}_i}.
\end{aligned}
\]
By hypothesis, the right-hand side has rank three.
Hence $\rank\mathcal{B}(\mathbf{e}_i,\mathbf{e}_j)+\rank\mathcal{B}(\mathbf{e}_i,\mathbf{e}_k)\geq3$.
Thus no two of the three singular matrices
\[
\mathcal{B}(\mathbf{e}_1,\mathbf{e}_2)\qquad\&\qquad
\mathcal{B}(\mathbf{e}_2,\mathbf{e}_3)\qquad\&\qquad
\mathcal{B}(\mathbf{e}_3,\mathbf{e}_1)
\]
can both have rank one.
Consequently, at least two have rank two.
After possibly relabeling the indices, we may assume that $\rank\mathcal{B}(\mathbf{e}_1,\mathbf{e}_2)=\rank\mathcal{B}(\mathbf{e}_1,\mathbf{e}_3)=2$.
It follows that $\mathcal{G}_{\mathbf{e}_1}|_P$ has three distinct real projective roots.
Since $\mathcal{G}_{\mathbf{e}_1}(\mathbf{e}_1)\ne0$ and $P=\spn(\mathbf{e}_1,\mathbf{e}_2)$, the pair $(\mathbf{e}_1,\mathbf{e}_2)$ is a regular trisecant.
\end{proof}

\section{Proofs of the main results}\label{Section:ProofOfTheMainResults}

\begin{proof}[Proof of \Cref{alternative}]
Let $\mathcal{T}\colon V^4\to\RR$ be symmetric and four-linear with diagonal $F$.
Suppose, towards a contradiction, that neither alternative of \Cref{alternative} holds.
Thus
\begin{enumerate}
    \item $\mathcal{B}(\mathbf{p},\mathbf{u})\ne0$ for every pair of independent vectors $\mathbf{p},\mathbf{u}\in V$, and
    \item $F$ admits no regular trisecant.
\end{enumerate}
We will show that these two conditions cannot hold simultaneously.

By \Cref{spin-line}, either $\mathcal{T}$ or $-\mathcal{T}$ admits a special line.
Replacing $\mathcal{T}$ by $-\mathcal{T}$ replaces $F$ by $-F$ and gives
\[
\mathcal{B}(\mathbf{p},\mathbf{u})\longmapsto-\mathcal{B}(\mathbf{p},\mathbf{u})
\qquad\&
\quad
\mathcal{Q}_{\mathbf{e}}\longmapsto-\mathcal{Q}_{\mathbf{e}}
\qquad\&
\quad
\mathcal{G}_{\mathbf{e}}(\mathbf{x})\longmapsto-\mathcal{G}_{\mathbf{e}}(\mathbf{x}).
\]
The last substitution holds because $\det(-M)=(-1)^3\det M$ for a $3\times3$ matrix $M$.
The vanishing of mixed polars, regularity of directions and projective roots of the cubics $\mathcal{G}_{\mathbf{e}}$ are unchanged.
Both alternatives of \Cref{alternative} are therefore invariant under this change of sign.
We may assume that $\mathcal{T}$ admits a special line $\PP(P)$.

By \Cref{ker-radial}, no line section of $F$ vanishes identically or has a real root of multiplicity at least three.
This excludes case~\textup{(i)} of \Cref{spin-special}.
Hence case~\textup{(ii)} holds, so $P$ has a basis $\mathbf{p},\mathbf{q}$ for which $F(x\mathbf{p}+y\mathbf{q})=(x^2+y^2)^2$.
In particular, $F(\mathbf{e})>0$ for every nonzero $\mathbf{e}\in P$.
Applying \Cref{ker-radial} once more gives $\det \mathcal{Q}_{\mathbf{e}}\neq 0$ for nonzero $\mathbf{e}\in P$.
By \Cref{inc-trisecant}, $F$ admits a regular trisecant, a contradiction.
\end{proof}

\begin{proof}[Proof of \Cref{main}]
The quartic in \Cref{sec:witness} has real Waring rank seven, so only the upper bound remains.
Let $F$ be any real ternary quartic and let $\mathcal{T}$ be its polarization, which exists by \Cref{bridge}.
Apply \Cref{alternative} to $\mathcal{T}$.
In the first case \Cref{bin-mixed} gives $\WaringRR(F)\leq7$, and in the second case \Cref{mov-seven} gives the same bound.
\end{proof}

\begingroup
\small\raggedright
\setlength{\bibsep}{5pt}
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup
\end{document}